\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[shortlabels]{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}

\newcommand{\Gm}{\mathbb{G}_{\mathrm{m}}}
\newcommand{\Ga}{\mathbb{G}_{\mathrm{a}}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Kbar}{\overline{K}}
\newcommand{\kbar}{\overline{k}}
\newcommand{\tA}{\widetilde{A}}

\newcommand{\Omg}{\Omega_K}
\newcommand{\into}{\hookrightarrow}

\begin{document}

\title{Weak approximation for homogeneous spaces of \texorpdfstring{$\SL_2$}{SL(2)}}

\date{\today}

\begin{abstract}
We observe that every homogeneous space of $\SL_2$ with a rational point over a field of characteristic $0$ is rational; for constant finite stabilizers, stable rationality already follows from a remark of Colliot-Th\'el\`ene and Sansuc. Consequently, over a number field $K$, weak approximation holds for all such homogeneous spaces, and the approximation property for Galois cohomology (the Grunwald problem) holds, with no exceptional places, for every closed $K$-subgroup of $\SL_2$ and for every finite $K$-subgroup of $\GL_2$. As an illustration, we discuss the twisted forms of the binary icosahedral group $\SL_2(\F_5)$ which are $K$-subgroups of $\SL_2$: they are exactly the pure inner forms of the stabilizer of Klein's icosahedral form, which is an outer form over $\Q$.
\end{abstract}

\maketitle

\subsection*{Statement on the use of AI}
Whenever the contributor, Giancarlo Lucchini Arteche, presented his reduction of the question whether the Brauer--Manin obstruction is the only obstruction to weak approximation for homogeneous spaces to the case of homogeneous spaces of $\SL_n$ with finite stabilizers \cite{LA17}, he was asked about the case of $\SL_2$. He has followed for a long while the progress on finite groups that can be embedded into $\SL_2$, and when he had an idea for the remaining case (certain twisted forms of the binary icosahedral group), he asked Claude Opus 5.5 (Anthropic) to fill in the details, in a conversation held in December 2026. His first prompt did not give all the details of his idea, but in the end they were not needed: Claude found the rationality argument of Section \ref{sec:A}, which settles the question for all $K$-subgroups of $\SL_2$ at once (the twisted forms of the binary icosahedral group which are $K$-subgroups of $\SL_{2,K}$ are covered by it, see Section \ref{sec:ico}) and makes a case-by-case treatment of the possible stabilizers unnecessary. Claude also produced the proofs, the examples of Section \ref{sec:ico} (the assertions on the matrices $S$ and $T$ were checked by computer: they generate a group of order $120$ which preserves $f$ and is stable under $\Gal(\Q(\zeta)/\Q)$, and whose conjugacy classes and traces are as described in Lemma \ref{lem:traces}), the search for prior work and the text of this note. The contributor has checked all the arguments; no human authorship is claimed for this note.

\section{Introduction}

Let $K$ be a number field, let $\Omg$ be its set of places and let $G$ be a linear algebraic group over $K$. We say that $G$ has the \emph{approximation property} for a finite set $S\subset\Omg$ if the restriction map
\begin{equation}\label{eq:GP}
H^1(K,G)\longrightarrow \prod_{v\in S}H^1(K_v,G)
\end{equation}
is surjective. When $G$ is a constant finite group, this is the \emph{Grunwald problem} for $G$: every family of local Galois extensions $(L_v/K_v)_{v\in S}$ whose groups embed into $G$ should be the family of completions of a global $G$-Galois algebra. For every embedding $G\into\SL_N$, the approximation property for all finite $S$ is equivalent to weak approximation for the homogeneous space $X=\SL_N/G$ (Lemma \ref{lem:WA-GP} below). Weak approximation may fail, as Wang's counterexample to Grunwald's theorem shows \cite{Wan48}, but a conjecture of Colliot-Th\'el\`ene \cite{CT03} predicts that the Brauer--Manin obstruction is the only obstruction to weak approximation on $X$. This is known for instance when $G$ is finite and abelian \cite{Bor96}, supersolvable \cite{HW24} or, by recent work of Demeio, solvable \cite{Dem26}; see also \cite{Har07,DLAN17} and the references therein. Moreover, the analogous question for homogeneous spaces of arbitrary connected linear groups reduces to the case of homogeneous spaces of $\SL_n$ with finite stabilizers \cite{LA17}.

The purpose of this note is to observe that homogeneous spaces of $\SL_2$ behave as nicely as one could hope.

\begin{theorem}\label{thm:main}
Let $k$ be a field of characteristic $0$.
\begin{enumerate}[(a)]
\item Every homogeneous space $X$ of $\SL_{2,k}$ such that $X(k)\neq\emptyset$ is $k$-rational.
\item Let $G$ be a finite $k$-group admitting a faithful representation $G\into\GL(V)$ with $\dim V=2$. Then $V/G$ is $k$-rational, and $\SL_N/G$ is stably $k$-rational for every embedding $G\into\SL_N$.
\end{enumerate}
In particular, if $k=K$ is a number field, then weak approximation holds for the homogeneous spaces in (a) and for the varieties $\SL_N/G$ in (b), and the approximation property \eqref{eq:GP} holds for every finite set $S\subset\Omg$, for every closed $K$-subgroup $G\subset\SL_{2,K}$ and for every finite $K$-subgroup $G\subset\GL_{2,K}$.
\end{theorem}

For constant groups, part (b) is due to Colliot-Th\'el\`ene and Sansuc (see the discussion of related work below); we include the short argument since it works verbatim for twisted groups, which is what we need for (a). Note that Theorem \ref{thm:main} concerns $K$-subgroups of $\SL_{2,K}$ and $\GL_{2,K}$, and that it holds with no exceptional places. It does not contradict Wang's counterexample, since the constant group $\Z/8\Z$ admits no faithful $2$-dimensional representation over $\Q$ (whereas the non-constant group $\mu_8\subset\SL_{2,\Q}$, embedded diagonally, does). More generally, a finite $K$-group $G$ such that $G(\Kbar)$ is isomorphic to a subgroup of $\SL_2(\Kbar)$ need not be a $K$-subgroup of $\SL_{2,K}$, and Theorem \ref{thm:main} says nothing about such groups (for solvable ones, see \cite{Dem26}). In Section \ref{sec:ico} we illustrate this with the twisted forms of the binary icosahedral group $\SL_2(\F_5)$: the forms which are $K$-subgroups of $\SL_{2,K}$ include outer forms, already over $\Q$ (the stabilizer of Klein's icosahedral form), but most forms are not of this kind (Propositions \ref{prop:ico} and \ref{prop:pure}).

\subsection*{Related work}
For constant finite groups, part (b) of Theorem \ref{thm:main} is due to Colliot-Th\'el\`ene and Sansuc: for every field $k$ and every finite subgroup $G\subset\GL_2(k)$, the field $k(V)^G$ is stably rational for every faithful representation $V$ of $G$ \cite[Remark 4.22]{CTS07}, and their argument (purity of $k(V)^G$ over $k(\PP(V))^G$ \cite[Proposition 4.5]{CTS07}, L\"uroth's theorem and the no-name lemma) is essentially the one we use in Lemma \ref{lem:V/G}. Combined with Lemma \ref{lem:WA-GP} and the stable birational invariance of weak approximation (or with Saltman's results \cite{Sal82}, see also \cite[Corollary 1.5.7]{Wit23}), this gives the approximation property for constant finite subgroups of $\GL_2(K)$, although we have not found this consequence stated explicitly. Over algebraically closed fields, the rationality of $V/G$ and of $\SL_2/G$ for finite subgroups $G\subset\SL_2$ is classical (see for instance \cite[\S1]{Pro10}). Finally, in their study of rational double points over nonclosed fields, Liedtke and Satriano showed that the classical finite subgroups of $\SL_2$ descend to subgroup schemes of $\SL_{2,k}$ over any field $k$, and in their construction of the binary icosahedral group scheme the Galois group acts, in general, through outer automorphisms \cite{LS25} (compare Proposition \ref{prop:ico}(c)). We have not found statement (a) of Theorem \ref{thm:main} in the literature over nonclosed fields, nor the case of non-constant groups in (b).

\subsection*{Conventions}
Throughout, $k$ denotes a field of characteristic $0$ with algebraic closure $\kbar$ and absolute Galois group $\Gamma_k$, and $K$ denotes a number field. Finite $k$-groups are identified with finite groups endowed with a continuous action of $\Gamma_k$. A $k$-variety is \emph{rational} (resp.\ \emph{stably rational}) if it is birational to an affine space (resp.\ if its product with some affine space is).

\section{Weak approximation and the approximation property}\label{sec:WA}

The following lemma is classical (see for instance \cite{Har07} or \cite{DLAN17}); we recall the argument for the reader's convenience.

\begin{lemma}\label{lem:WA-GP}
Let $G\subset\SL_N$ be a closed $K$-subgroup, let $X=\SL_N/G$ and let $S\subset\Omg$ be finite. Then $X(K)$ is dense in $\prod_{v\in S}X(K_v)$ if and only if the map \eqref{eq:GP} is surjective. In particular, weak approximation for $\SL_N/G$ does not depend on the embedding $G\into\SL_N$.
\end{lemma}

\begin{proof}
For $F=K$ or $F=K_v$, the exact sequence of pointed sets $\SL_N(F)\to X(F)\to H^1(F,G)\to H^1(F,\SL_N)=1$ identifies $H^1(F,G)$ with the set of $\SL_N(F)$-orbits in $X(F)$ \cite[I.5.4, Cor.~1]{Ser02}. Since $\SL_N\to X$ is smooth and surjective, these orbits are open in $X(K_v)$ by the implicit function theorem. Thus density of $X(K)$ implies that every family of orbits meets $X(K)$, that is, the surjectivity of \eqref{eq:GP}. Conversely, given $(x_v)\in\prod_{v\in S}X(K_v)$, surjectivity gives $x\in X(K)$ and $g_v\in\SL_N(K_v)$ with $x_v=g_vx$. Since $\SL_N$ is $K$-rational, $\SL_N(K)$ is dense in $\prod_{v\in S}\SL_N(K_v)$, and $gx$ is close to $(x_v)$ for $g\in\SL_N(K)$ close to $(g_v)$.
\end{proof}

We will also use the well-known fact that, for smooth and geometrically integral $K$-varieties, weak approximation is invariant under stable birational equivalence (this follows from the implicit function theorem). In particular, smooth stably rational varieties satisfy weak approximation.

\section{Rationality of homogeneous spaces of \texorpdfstring{$\SL_2$}{SL(2)}}\label{sec:A}

\begin{lemma}\label{lem:V/G}
Let $V$ be a $2$-dimensional $k$-vector space and let $G\subset\GL(V)$ be a finite $k$-subgroup. Then $V/G$ is $k$-rational. More precisely, $V/G$ is $k$-birational to $\PP^1_k\times\Gm$.
\end{lemma}

\begin{proof}
The scalar matrices in $G$ form a finite subgroup of $\Gm$, that is, a subgroup $\mu_r$ for some $r\geq 1$. Let $\overline G=G/\mu_r$ be the image of $G$ in $\PGL(V)$; it acts faithfully on $\PP(V)\cong\PP^1_k$, hence freely on a dense open $\overline G$-stable subset $U\subset\PP(V)$. Let $W\subset V\smallsetminus\{0\}$ be the preimage of $U$. The map $W\to U$ is a $G$-equivariant $\Gm$-torsor, and the actions of $G$ and $\Gm$ on $W$ commute. If $\lambda\in\Gm(\kbar)$ and $g\in G(\kbar)$ satisfy $gw=\lambda w$ for some $w\in W(\kbar)$, then the image of $g$ in $\overline G$ fixes $[w]\in U$, hence $g\in\mu_r$ and $\lambda=g$. It follows that $\Gm/\mu_r$ acts freely on $W/G$, with quotient $U/\overline G$, that is, $W/G\to U/\overline G$ is a torsor under $\Gm/\mu_r\cong\Gm$. By Hilbert's Theorem 90 this torsor is generically trivial, so that $V/G$ is birational to $(\PP(V)/\overline G)\times\Gm$. Finally, $\PP(V)/\overline G$ is a smooth projective geometrically rational curve with a $k$-point (the image of any point of $\PP(V)(k)$), hence it is isomorphic to $\PP^1_k$.
\end{proof}

\begin{proposition}\label{prop:finite}
Let $G\subset\SL_{2,k}$ be a finite $k$-subgroup and let $V=k^2$ be the standard representation. Then $\SL_2/G$ is $k$-birational to $(V\smallsetminus\{0\})/G\times\A^1$, hence it is $k$-rational.
\end{proposition}

\begin{proof}
Let $e_1=(1,0)$ and let $U\subset\SL_2$ be the stabilizer of $e_1$ (the upper unitriangular matrices, so that $U\cong\Ga$). The map $p\colon\SL_2\to V\smallsetminus\{0\}$, $g\mapsto ge_1$, is a $U$-torsor for the action of $U$ by right multiplication, and it is equivariant for the actions of $G$ by left multiplication. A nontrivial element of $G(\kbar)$ has finite order, hence it is semisimple with eigenvalues $\zeta^{\pm1}$ for some $\zeta\neq1$, and it fixes no nonzero vector. Thus $G$ acts freely on $V\smallsetminus\{0\}$ and $p$ descends to a $U$-torsor $G\backslash\SL_2\to G\backslash(V\smallsetminus\{0\})$, which is generically trivial since $H^1(F,\Ga)=0$ for every field $F$. We conclude by noting that $g\mapsto g^{-1}$ induces an isomorphism $\SL_2/G\cong G\backslash\SL_2$ and by applying Lemma \ref{lem:V/G}.
\end{proof}

\begin{proposition}\label{prop:posdim}
Let $G\subset\SL_{2,k}$ be a closed $k$-subgroup of positive dimension. Then $\SL_2/G$ is $k$-rational.
\end{proposition}

\begin{proof}
Let $G^0$ be the neutral component of $G$, which is defined over $k$. If $\dim G=3$ then $G=\SL_2$. If $\dim G=2$, then $G^0$ is solvable, hence it is a Borel subgroup; since Borel subgroups are self-normalizing, $G=G^0$ and $\SL_2/G\cong\PP^1_k$. Assume now that $\dim G=1$.

If $G^0$ is unipotent, then $N_{\SL_2}(G^0)$ is the unique Borel subgroup containing $G^0$; it is defined over $k$, hence conjugate under $\SL_2(k)$ to the upper triangular subgroup $B$ (recall that Borel subgroups of $\SL_2$ correspond to points of $\PP^1$). We may thus assume that $G^0=U$ is the group of upper unitriangular matrices and $U\subset G\subset B$. Then $G/U$ is a finite subgroup of $B/U\cong\Gm$, that is, $G/U=\mu_m$ for some $m\geq1$, and with the notation of the previous proof, $\SL_2/G=(\SL_2/U)/\mu_m\cong(V\smallsetminus\{0\})/\mu_m$, where $\mu_m$ acts on $V$ by homotheties. This variety is $k$-rational by Lemma \ref{lem:V/G} (it is in fact a $\Gm$-torsor over $\PP^1_k$).

If $G^0=T$ is a torus, then $G\subset N_{\SL_2}(T)$, and either $G=T$ or $G=N_{\SL_2}(T)$, since $[N_{\SL_2}(T):T]=2$. Let $L$ be the splitting algebra of $T$ (a quadratic \'etale $k$-algebra) and let $\ell_1,\ell_2\in\PP^1(\kbar)$ be the two lines fixed by $T$. The map $g\mapsto(g\ell_1,g\ell_2)$ identifies $\SL_2/T$ with the complement of the diagonal in the Weil restriction $R_{L/k}(\PP^1_L)$ (which is $\PP^1_k\times\PP^1_k$ when $L=k\times k$), and $\SL_2/N_{\SL_2}(T)$ with the variety of unordered pairs of distinct points of $\PP^1_k$, that is, with the complement of a smooth conic in $\PP^2_k$. Both are open subsets of rational varieties.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
If $x\in X(k)$ and $G$ is its stabilizer, then $X\cong\SL_2/G$, so (a) follows from Propositions \ref{prop:finite} and \ref{prop:posdim}. The first part of (b) is Lemma \ref{lem:V/G}. For the second part, let $G\into\SL_N$ be an embedding and consider $Y=(\SL_N\times V)/G$. On the one hand, since $G$ acts freely on $\SL_N$, the projection $Y\to\SL_N/G$ is a vector bundle, so that $Y$ is birational to $\SL_N/G\times\A^2$. On the other hand, if $V^\circ\subset V$ is a dense open subset on which $G$ acts freely, then $(\SL_N\times V^\circ)/G\to V^\circ/G$ is an $\SL_N$-torsor (for the action of $\SL_N$ by right multiplication), which is generically trivial since $\SL_N$ is special. Hence $Y$ is birational to $V/G\times\SL_N$, which is rational. This is the classical no-name argument, see \cite{CTS07}.

The statements over number fields follow from Lemma \ref{lem:WA-GP} and the stable birational invariance of weak approximation.
\end{proof}

\section{Twisted forms of the binary icosahedral group}\label{sec:ico}

Let $\tA_5\cong\SL_2(\F_5)$ be the binary icosahedral group, that is, the double cover of $A_5$. Recall that $\Aut(\SL_2(\F_5))\cong\Aut(A_5)\cong S_5$ (an automorphism of the perfect group $\tA_5$ inducing the identity on $A_5$ is trivial, and every automorphism of $A_5$ is induced by conjugation in a double cover of $S_5$). Hence the $k$-forms of $\SL_2(\F_5)$ are classified by $H^1(k,S_5)$, that is, by quintic \'etale $k$-algebras $E$. We denote by $G_E$ the form attached to $E$ and by $\Delta(E)$ the discriminant algebra of $E$, that is, the quadratic \'etale $k$-algebra attached to the composite of $\Gamma_k\to S_5$ with the sign. An element $\sigma\in\Gamma_k$ acts on $G_E(\kbar)$ by an outer automorphism if and only if it acts nontrivially on $\Delta(E)$; in particular, $G_E$ is an inner form if and only if $\Delta(E)\cong k\times k$.

We will use the following elementary facts on traces, where $\tau$ denotes the nontrivial automorphism of $\Q(\sqrt5)$.

\begin{lemma}\label{lem:traces}
Let $H\subset\SL_2(\kbar)$ be a subgroup isomorphic to $\SL_2(\F_5)$, and let $\chi(h)=\operatorname{tr}h$ for $h\in H$.
\begin{enumerate}[(i)]
\item The elements of order $5$ of $H$ form two conjugacy classes, namely those of $g$ and $g^2$ for any such element $g$, and the outer automorphisms of $H$ exchange them.
\item The function $\chi$ takes the values $2,-2,-1,0,1$ on the elements of order $1,2,3,4,6$ respectively, it takes the value $(-1+\sqrt5)/2$ on one of the two classes of elements of order $5$ and the value $(-1-\sqrt5)/2$ on the other one, and $\chi(h)=-\chi(-h)$ for every $h\in H$. In particular, $\chi$ takes values in $\Q(\sqrt5)$, and it is determined by its value on one element of order $5$.
\item If $\alpha$ is an automorphism of $H$, then $\chi\circ\alpha=\chi$ if $\alpha$ is inner, and $\chi\circ\alpha=\tau\circ\chi$ otherwise. In particular, an automorphism of $H$ preserves $\chi$ if and only if it is inner.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $-1$ is the only element of order $2$ in $\SL_2(\kbar)$, the center of $H$ is $\{\pm1\}$ and $H/\{\pm1\}\cong A_5$. The elements of $H$ have order $1,2,3,4,5,6$ or $10$ (the elements of $A_5$ have order $1,2,3$ or $5$, and $-1$ is the only element of order $2$ of $H$), and an element $h\in H$ of order $n$ is diagonalizable with eigenvalues $\lambda^{\pm1}$ for a primitive $n$-th root of unity $\lambda$, so that $\chi(h)=\lambda+\lambda^{-1}$. This gives the values $2,-2,-1,0,1$ for $n=1,2,3,4,6$, and $\chi(h)=\zeta^a+\zeta^{-a}\in\{(-1\pm\sqrt5)/2\}$ with $a\in\{1,2\}$ for $n=5$, where $\zeta$ is a fixed primitive $5$-th root of unity. Moreover $\chi(-h)=-\chi(h)$, and $-h$ has order $5$ if $h$ has order $10$.

The projection $H\to A_5$ induces a bijection between the elements of order $5$ of $H$ and the $5$-cycles of $A_5$ (of the two preimages $\pm h$ of a $5$-cycle, exactly one has order $5$), and two elements $h_1,h_2$ of order $5$ are conjugate in $H$ if and only if their images are conjugate in $A_5$ (if the images satisfy $\bar h_1=\bar x\bar h_2\bar x^{-1}$, then $h_1=\pm xh_2x^{-1}$, and the sign is $+$ since $-xh_2x^{-1}$ has order $10$). Let $c$ be a $5$-cycle. Its centralizer in $S_5$ is $\langle c\rangle\subset A_5$, so that its conjugacy class in $S_5$, which consists of the $24$ five-cycles, splits into two classes in $A_5$; since $c^2$ is conjugate to $c$ by an odd permutation (for $c=(1\,2\,3\,4\,5)$, by the $4$-cycle $(2\,3\,5\,4)$), these classes are those of $c$ and $c^2$, and they are exchanged by the outer automorphisms of $A_5$. Since an automorphism of $H$ is inner if and only if the induced automorphism of $A_5$ is inner ($H$ being perfect), this proves (i). If $g\in H$ has order $5$ and $\chi(g)=\zeta^a+\zeta^{-a}$, then $\chi(g^2)=\zeta^{2a}+\zeta^{-2a}=\tau(\chi(g))$, because the automorphism $\zeta\mapsto\zeta^2$ of $\Q(\zeta)$ induces $\tau$ on $\Q(\sqrt5)$. Together with (i), this proves (ii).

Inner automorphisms preserve traces. If $\alpha$ is an outer automorphism, then $\alpha$ preserves the order of elements and fixes $-1$, and by (i) it maps the class of an element $g$ of order $5$ to the class of $g^2$. Hence $\chi(\alpha(g))=\chi(g^2)=\tau(\chi(g))$ for $g$ of order $5$, $\chi(\alpha(h))=-\chi(\alpha(-h))=\tau(\chi(h))$ for $h$ of order $10$, and $\chi(\alpha(h))=\chi(h)=\tau(\chi(h))$ for the remaining elements, whose traces are rational. This proves (iii), the last assertion following from the fact that $\chi$ takes irrational values.
\end{proof}

\begin{proposition}\label{prop:ico}
Let $E$ be a quintic \'etale $k$-algebra.
\begin{enumerate}[(a)]
\item If $G_E$ is isomorphic to a $k$-subgroup of $\SL_{2,k}$, then $\Delta(E)\cong k[X]/(X^2-5)$.
\item The constant group $\SL_2(\F_5)$, that is, $G_E$ for $E=k^5$, is isomorphic to a $k$-subgroup of $\SL_{2,k}$ if and only if $\sqrt5\in k$ and the quaternion algebra $(-1,-1)_k$ is split. When $k$ is a number field, this means that $\sqrt5\in k$ and $k$ has no real place.
\item Let $f=xy(x^{10}+11x^5y^5-y^{10})\in\Q[x,y]$ be Klein's icosahedral form, and let $G_f\subset\SL_{2,\Q}$ be its stabilizer for the action of $\SL_2$ on binary forms by linear substitution. Then $G_f$ is a finite $\Q$-subgroup of $\SL_{2,\Q}$ such that $G_f(\overline{\Q})\cong\SL_2(\F_5)$, and $G_f\cong G_E$ for $E=\Q\times\Q(\zeta_5)$. In particular, $G_f$ is an outer form, and so is $G_f\times_\Q k$ for every $k$ such that $\sqrt5\notin k$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Assume that $G_E\subset\SL_{2,k}$, let $\chi(h)=\operatorname{tr}h$ for $h\in G_E(\kbar)$, and let $g\in G_E(\kbar)$ be an element of order $5$. Since the inclusion $G_E\subset\SL_{2,k}$ is defined over $k$, we have $\sigma(\chi(g))=\chi(\sigma(g))$ for $\sigma\in\Gamma_k$. If $\sigma$ acts on $G_E(\kbar)$ by an inner automorphism, Lemma \ref{lem:traces}(iii) gives $\sigma(\chi(g))=\chi(g)$, hence $\sigma(\sqrt5)=\sqrt5$, since $\chi(g)=(-1\pm\sqrt5)/2$ by Lemma \ref{lem:traces}(ii); if $\sigma$ acts by an outer automorphism, it gives $\sigma(\chi(g))=\tau(\chi(g))$, hence $\sigma(\sqrt5)=-\sqrt5$. Thus $\Delta(E)$ and $k[X]/(X^2-5)$ correspond to the same quadratic character of $\Gamma_k$.

(b) If the constant group $\SL_2(\F_5)$ is a $k$-subgroup of $\SL_{2,k}$, then the traces of its elements lie in $k$, so that $\sqrt5\in k$ by Lemma \ref{lem:traces}(ii). Assume now that $\sqrt5\in k$. Let $D=(-1,-1)_{\Q(\sqrt5)}$, with standard basis $1,i,j,k$, and let $\tau=(1+\sqrt5)/2$. By \cite[1.4 and 8.5]{Tit80}, the $120$ elements obtained from $1$, $(1+i+j+k)/2$ and $(1+\tau^{-1}i+\tau j)/2$ by an even permutation of $1,i,j,k$ and arbitrary changes of sign form a subgroup of the group of norm one elements of $D$ which surjects onto $\SL_2(\F_4)\cong A_5$ with kernel $\{\pm1\}$, and $-1$ is its only element of order $2$. Since the Schur multiplier of $A_5$ has order $2$ and $A_5\times\Z/2$ has more than one involution, this subgroup is isomorphic to $\SL_2(\F_5)$. It spans $D$ over $\Q(\sqrt5)$, since it contains $\pm1,\pm i,\pm j,\pm k$. Let $\chi_D$ be the character of the resulting embedding $\SL_2(\F_5)\into(D\otimes_{\Q(\sqrt5)}\kbar)^*\cong\GL_2(\kbar)$, which is the reduced trace; the simple component of $k[\SL_2(\F_5)]$ attached to $\chi_D$ is $D\otimes_{\Q(\sqrt5)}k=(-1,-1)_k$. By Lemma \ref{lem:traces}(ii) and (iii), the trace of any embedding $\iota\colon\SL_2(\F_5)\into\SL_2(\kbar)$ is either $\chi_D$ or $\chi_D\circ\alpha$ for an outer automorphism $\alpha$, so that $\iota$ or $\iota\circ\alpha^{-1}$ has character $\chi_D$; moreover $\iota$ is absolutely irreducible, since $\SL_2(\F_5)$ is not abelian. Hence an embedding $\SL_2(\F_5)\into\SL_2(k)$ exists if and only if $(-1,-1)_k\cong M_2(k)$. Finally, $D$ is ramified exactly at the two real places of $\Q(\sqrt5)$: it is unramified at the odd primes, and it splits at the prime above $2$, since $2$ is inert in $\Q(\sqrt5)$ and $(-1,-1)_{\Q_2}$ is split by every quadratic extension of $\Q_2$. Hence, for a number field $k\supset\Q(\sqrt5)$, $D\otimes_{\Q(\sqrt5)}k$ is split if and only if $k$ has no real place.

(c) The stabilizer $G_f$ is a closed $\Q$-subgroup of $\SL_{2,\Q}$, and it is finite since $f$ has $12$ distinct zeros in $\PP^1$. Let $\zeta\in\overline{\Q}$ be a primitive $5$-th root of unity. The matrices
\[T=\begin{pmatrix}\zeta^3&0\\0&\zeta^2\end{pmatrix},\qquad S=\frac{1}{\sqrt5}\begin{pmatrix}-(\zeta-\zeta^4)&\zeta^2-\zeta^3\\ \zeta^2-\zeta^3&\zeta-\zeta^4\end{pmatrix}\]
preserve $f$ and generate a subgroup of $\SL_2(\Q(\zeta))$ of order $120$ isomorphic to $\SL_2(\F_5)$, whose image in $\PGL_2$ is the group of rotations of the icosahedron \cite{Kle84}. Since $A_5$ is a maximal finite subgroup of $\PGL_2(\overline{\Q})$, the image of $G_f(\overline{\Q})$ in $\PGL_2(\overline{\Q})$ is this icosahedral group, and hence $G_f(\overline{\Q})=\langle S,T\rangle\cong\SL_2(\F_5)$. In particular, the action of $\Gamma_\Q$ on $G_f(\overline{\Q})$ factors through $\Gal(\Q(\zeta)/\Q)\cong(\Z/5\Z)^*$. If $\sigma(\zeta)=\zeta^2$, then $\sigma(T)=T^2$, which is not conjugate to $T$ since $\operatorname{tr}T=\zeta^2+\zeta^3\neq\zeta+\zeta^4=\operatorname{tr}T^2$; hence $\sigma$ acts by an outer automorphism. Moreover $\sigma^2(T)=T^{-1}\neq T$, so that $\Gamma_\Q$ acts on $G_f(\overline{\Q})$ through a cyclic subgroup of order $4$ of $\Aut(\SL_2(\F_5))\cong S_5$, which is generated by a $4$-cycle. The corresponding quintic algebra is $E=\Q\times\Q(\zeta)$, and $\Delta(E)\cong\Q(\sqrt5)$. The last assertion follows, since $\Delta(E\otimes_\Q k)\cong k[X]/(X^2-5)$.
\end{proof}

\begin{proposition}\label{prop:pure}
Let $G_0=G_f\times_\Q k$. A $k$-form of $\SL_2(\F_5)$ is isomorphic to a $k$-subgroup of $\SL_{2,k}$ if and only if it is a pure inner form of $G_0$, that is, isomorphic to the twist ${}_cG_0$ of $G_0$ by a cocycle $c\in Z^1(k,G_0)$.
\end{proposition}

\begin{proof}
All subgroups of $\SL_2(\kbar)$ isomorphic to $\SL_2(\F_5)$ are conjugate under $\SL_2(\kbar)$. Indeed, if $\iota,\iota'\colon\SL_2(\F_5)\into\SL_2(\kbar)$ are two embeddings, then by Lemma \ref{lem:traces}(ii) and (iii) the trace of $\iota'$ is either the trace of $\iota$ or the trace of $\iota\circ\alpha$ for an outer automorphism $\alpha$; two representations with the same character are isomorphic, hence conjugate under $\GL_2(\kbar)$, and also under $\SL_2(\kbar)$ after rescaling; and $\iota\circ\alpha$ has the same image as $\iota$. Moreover, $N_{\SL_2}(G_0)=G_0$: an element of the normalizer induces an automorphism of $G_0(\kbar)$ which preserves traces, hence an inner automorphism by Lemma \ref{lem:traces}(iii), so that it lies in $G_0(\kbar)$ times the centralizer of $G_0(\kbar)$ in $\SL_2(\kbar)$, which is $\{\pm1\}$ by Schur's lemma. Let $G\subset\SL_{2,k}$ be a $k$-subgroup with $G(\kbar)\cong\SL_2(\F_5)$, and write $G(\kbar)=gG_0(\kbar)g^{-1}$ with $g\in\SL_2(\kbar)$. Since $G$ and $G_0$ are $\Gamma_k$-stable, $c_\sigma=g^{-1}\sigma(g)$ normalizes $G_0(\kbar)$, hence lies in $G_0(\kbar)$, and conjugation by $g$ identifies $G$ with ${}_cG_0$. Conversely, if $c\in Z^1(k,G_0)$, then $c$ becomes a coboundary in $\SL_2$, since $H^1(k,\SL_2)=1$: we have $c_\sigma=g^{-1}\sigma(g)$ with $g\in\SL_2(\kbar)$, and $gG_0g^{-1}$ is a $k$-subgroup of $\SL_{2,k}$ isomorphic to ${}_cG_0$.
\end{proof}

In particular, Proposition \ref{prop:pure} gives another proof of Proposition \ref{prop:ico}(a), since pure inner twists do not change the outer action of $\Gamma_k$.

\begin{corollary}\label{cor:ico}
Let $K$ be a number field. The approximation property \eqref{eq:GP} holds, for every finite set $S\subset\Omg$, for every $K$-form of $\SL_2(\F_5)$ which is isomorphic to a $K$-subgroup of $\SL_{2,K}$. These are exactly the pure inner forms of $G_f\times_\Q K$; they include the constant group $\SL_2(\F_5)$ when $\sqrt5\in K$ and $K$ has no real place, and the outer forms $G_f\times_\Q K$ for every $K$ such that $\sqrt5\notin K$.
\end{corollary}

\begin{remark}
For the constant group $\SL_2(\F_5)$, the approximation property is known over every number field: $\SL_2(\F_5)$ has a generic extension over $\Q$ \cite{Pla07}, and generic extensions yield the approximation property \cite{Sal82}. Corollary \ref{cor:ico} gives an elementary argument when $K\supset\Q(\sqrt5)$ is totally imaginary. On the other hand, by Proposition \ref{prop:ico}(a), the forms $G_E$ with $\Delta(E)\not\cong K[X]/(X^2-5)$ are not $K$-subgroups of $\SL_{2,K}$; for instance, if $L/K$ is a quadratic extension different from $K(\sqrt5)/K$ and $E=L\times K^3$ (so that $\Gamma_K$ acts on $\SL_2(\F_5)$ through $\Gal(L/K)$, by conjugation by a transposition of $S_5$), then Theorem \ref{thm:main} does not apply to $G_E$.
\end{remark}


\end{document}